\documentclass[11pt,leqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Cov}{Cov}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\prf}[1]{\phantomsection\label{pr:#1}}
\newcommand{\linkpf}[1]{\hyperref[#1]{\ref*{#1}}\enspace\hyperref[pr:#1]{p.~\pageref*{pr:#1}}}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\newcommand{\bfun}{\mathcal B}

\newcommand{\op}{\mathrm{op}}

\newcommand{\ind}{\mathbf1}
\title[Entropy production for simultaneous jumps]{Sharp transitions in entropy production for simultaneous jumps}
\hypersetup{pdftitle={Sharp transitions in entropy production for simultaneous jumps},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
We determine when a simultaneous update of many weak channels first has modified log-Sobolev rate below one. Under a Lindeberg condition the transition occurs at a universal value of twice the sum of the largest row divergences, approximately $4.14702$. Scalar tests and matrices of arbitrary size have the same threshold. More generally, for stationary channels with vanishing maximal correlation and uniformly integrable row entropies, a scalar mixture of one transition law and the stationary law decides the sign away from equality. For Gaussian observation of independent quartic spins we determine the whole limiting deficit on the scale $ns^2\to T\in(0,\infty)$, where $s$ is the precision. This limit holds for matrices of size $e^{o(n)}$. With arbitrary separate log-concave changes, one repeated linear field attains the limit. We determine its asymptotics at both ends of the window and prove strict improvement over the symmetric law at every finite time.
\end{abstract}
\maketitle
\tableofcontents
\smallskip
\noindent\begin{minipage}{\linewidth}\small
\begin{tabularx}{\linewidth}{@{}p{.28\linewidth}Xl@{}}
\toprule
Setting & Sharp conclusion & Result, proof\\\midrule
Small maximal correlation & One row decides the transition, uniformly in matrix size. & \linkpf{row}\\
Independent weak jumps & Universal threshold and first tensor power. & \linkpf{normal}\\
Quartic spins, $ns^2\to T$ & One field attains the optimum for size $e^{o(n)}$. & \linkpf{quart}\\
Optimizing field & Strict asymmetry and both limiting scales. & \linkpf{ends}\\
Gamma and Laplace reports & Sharp constants for bounded and unbounded signals. & \linkpf{noise}\\
Separated eigenvalues & A dimension-free estimate at the scale of the test. & \linkpf{bands}\\
\bottomrule
\end{tabularx}\end{minipage}

\section{The transition}
A clock rings at rate one. At each ring all coordinates update independently. If the transition forgets its input, the entropy of a density decays at least as fast as $e^{-t}$. A very weak dependence on each input can change this rate once enough coordinates share the clock. The extremizing tests can give substantial mass to configurations of very small probability.

Let $K$ be a transition on a standard Borel space with stationary probability $\mu$. Its operator $A$ on densities takes conditional expectation of the old test given the new state. Write $k_x(y)=dK_x/d\mu(y)$ when rows have densities. For positive semidefinite matrix functions $F$ put
\[
 \begin{split}
 M&=\E F,\quad D(U\Vert V)=\Tr(U\log U-U\log V-U+V),\\
 H(F)&=\E D(F\Vert M),\qquad N(F)=H(AF)-\E D(AF\Vert F).
 \end{split}
\]
Use finite means, $0\log0=0$ and infinite cost for a support violation. Put
\[
 c_d(A)=\sup_{0<H(F)<\infty}\frac{N(F)}{H(F)},\qquad
 c(A)=\sup_{d\ge1}c_d(A)
\]
with matrix size $d$ in the first supremum. The complete modified log-Sobolev rate in the entropy production convention is $1-c(A)$. Indeed on bounded positive spectral intervals $N(F)=\E\Tr AF(\log F-\log M)$, giving the derivative for the generator $A-I$. We use the divergence definition throughout, including for singular tests. The one-step and infinitesimal coefficients have different behaviour \cite{ccgp,gr}. All the upper bounds below allow the mean and its spectrum to vary.

For any scalar likelihood ratio $r$ with $\E r=1$ write
\begin{equation}\label{beta}
 \bfun(r)=\sup_{0<w<1}
 \frac{\E[(1-w+wr)\log(1-w+wr)]+\log(1-w)}{w}.
\end{equation}
The first term of the numerator is the entropy of the output when only a fraction $w$ of the mass comes from one row. The other term is the cost of leaving mass $1-w$ to receive it.

\begin{maintheorem}\label{row}
Suppose a sequence of stationary updates has row densities and
\begin{equation}\label{ui}
 \|A\|_{L^2_0\to L^2_0}\to0,\qquad
 \lim_{L\to\infty}\limsup\operatorname*{ess\,sup}_x
          \int_{k_x>L} k_x\log k_x\dd\mu=0.
\end{equation}
Let $b(A)=\operatorname*{ess\,sup}_x\bfun(k_x)$.
If $\limsup b(A)<0$, then eventually $N(F)<0$ for every nonconstant test in every finite size, and $c(A)\le0$. If $\liminf b(A)>0$, then eventually $c_1(A)>0$. In the first case $c(A)=0$ whenever the space admits events of arbitrarily small positive probability.
\end{maintheorem}

For a standard normal $G$ put $R_v=e^{\sqrt vG-v/2}$, $B(v)=\bfun(R_v)$. There is a unique $v_*>0$ such that $B(v_*)=0$. Numerically $v_*\simeq4.14702$ and the maximizing $w$ there is about $0.53573$. The definition by \eqref{beta} fixes the constant.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.93cm,y=1cm]
\begin{scope}
\draw[->] (0,1.05)--(5.4,1.05) node[right] {$w$};
\draw[->] (0,0)--(0,3.85);
\node[above] at (2.5,3.85) {$\big[H(1-w+wR_v)+\log(1-w)\big]/w$};
\foreach \x/\v in {0/0,2.5/{1/2},5/1}{\draw (\x,1)--(\x,1.1) node[below=4pt] {\scriptsize $\v$};}
\node[left] at(0,1.05){$0$};
\node[left] at(0,.25){$-1$};
\begin{scope}\clip (-.05,0) rectangle (5.01,3.45);
\draw[very thick,Blue] plot coordinates {(0.00000,0.25000) (0.04000,0.26526) (0.07999,0.27815) (0.11999,0.28956) (0.15998,0.29988) (0.19998,0.30933) (0.23998,0.31806) (0.27997,0.32618) (0.31997,0.33376) (0.35996,0.34088) (0.39996,0.34757) (0.43996,0.35387) (0.47995,0.35983) (0.51995,0.36547) (0.55994,0.37080) (0.59994,0.37586) (0.63994,0.38066) (0.67993,0.38521) (0.71993,0.38953) (0.75992,0.39363) (0.79992,0.39751) (0.83992,0.40120) (0.87991,0.40469) (0.91991,0.40799) (0.95990,0.41112) (0.99990,0.41407) (1.03990,0.41685) (1.07989,0.41947) (1.11989,0.42193) (1.15988,0.42423) (1.19988,0.42638) (1.23988,0.42838) (1.27987,0.43023) (1.31987,0.43193) (1.35986,0.43350) (1.39986,0.43492) (1.43986,0.43620) (1.47985,0.43734) (1.51985,0.43835) (1.55984,0.43921) (1.59984,0.43994) (1.63984,0.44054) (1.67983,0.44100) (1.71983,0.44132) (1.75982,0.44151) (1.79982,0.44156) (1.83982,0.44147) (1.87981,0.44124) (1.91981,0.44088) (1.95980,0.44037) (1.99980,0.43972) (2.03980,0.43893) (2.07979,0.43800) (2.11979,0.43691) (2.15978,0.43568) (2.19978,0.43430) (2.23978,0.43276) (2.27977,0.43107) (2.31977,0.42922) (2.35976,0.42721) (2.39976,0.42503) (2.43976,0.42268) (2.47975,0.42016) (2.51975,0.41746) (2.55974,0.41457) (2.59974,0.41151) (2.63974,0.40825) (2.67973,0.40479) (2.71973,0.40113) (2.75972,0.39726) (2.79972,0.39317) (2.83972,0.38886) (2.87971,0.38432) (2.91971,0.37954) (2.95970,0.37452) (2.99970,0.36923) (3.03970,0.36368) (3.07969,0.35786) (3.11969,0.35174) (3.15968,0.34533) (3.19968,0.33860) (3.23968,0.33154) (3.27967,0.32415) (3.31967,0.31639) (3.35966,0.30826) (3.39966,0.29973) (3.43966,0.29079) (3.47965,0.28141) (3.51965,0.27157) (3.55964,0.26124) (3.59964,0.25039) (3.63964,0.23900) (3.67963,0.22702) (3.71963,0.21443) (3.75962,0.20118) (3.79962,0.18723) (3.83962,0.17252) (3.87961,0.15699) (3.91961,0.14060) (3.95960,0.12327) (3.99960,0.10491) (4.03960,0.08545) (4.07959,0.06479) (4.11959,0.04280) (4.15958,0.01937) (4.19958,-0.00566) (4.23958,-0.03245) (4.27957,-0.06121) (4.31957,-0.09218) (4.35956,-0.12563) (4.39956,-0.16190) (4.43956,-0.20140) (4.47955,-0.24462) (4.51955,-0.29218) (4.55954,-0.34487) (4.59954,-0.40371) (4.63954,-0.47003) (4.67953,-0.54566) (4.71953,-0.63316) (4.75952,-0.73629) (4.79952,-0.86091) (4.83952,-1.01687) (4.87951,-1.22264) (4.91951,-1.51979) (4.95950,-2.04063) (4.99950,-5.51909)};
\draw[very thick,Rust] plot coordinates {(0.00000,0.25000) (0.04000,0.34725) (0.07999,0.40647) (0.11999,0.45280) (0.15998,0.49167) (0.19998,0.52546) (0.23998,0.55552) (0.27997,0.58268) (0.31997,0.60749) (0.35996,0.63037) (0.39996,0.65161) (0.43996,0.67143) (0.47995,0.69003) (0.51995,0.70754) (0.55994,0.72408) (0.59994,0.73976) (0.63994,0.75465) (0.67993,0.76881) (0.71993,0.78233) (0.75992,0.79523) (0.79992,0.80757) (0.83992,0.81940) (0.87991,0.83073) (0.91991,0.84161) (0.95990,0.85205) (0.99990,0.86209) (1.03990,0.87175) (1.07989,0.88104) (1.11989,0.88998) (1.15988,0.89860) (1.19988,0.90689) (1.23988,0.91488) (1.27987,0.92258) (1.31987,0.93000) (1.35986,0.93715) (1.39986,0.94403) (1.43986,0.95066) (1.47985,0.95704) (1.51985,0.96318) (1.55984,0.96908) (1.59984,0.97476) (1.63984,0.98021) (1.67983,0.98544) (1.71983,0.99045) (1.75982,0.99525) (1.79982,0.99985) (1.83982,1.00423) (1.87981,1.00841) (1.91981,1.01239) (1.95980,1.01617) (1.99980,1.01975) (2.03980,1.02314) (2.07979,1.02632) (2.11979,1.02931) (2.15978,1.03210) (2.19978,1.03470) (2.23978,1.03709) (2.27977,1.03929) (2.31977,1.04129) (2.35976,1.04309) (2.39976,1.04469) (2.43976,1.04608) (2.47975,1.04727) (2.51975,1.04825) (2.55974,1.04901) (2.59974,1.04956) (2.63974,1.04989) (2.67973,1.05000) (2.71973,1.04988) (2.75972,1.04953) (2.79972,1.04893) (2.83972,1.04810) (2.87971,1.04701) (2.91971,1.04567) (2.95970,1.04406) (2.99970,1.04218) (3.03970,1.04002) (3.07969,1.03756) (3.11969,1.03481) (3.15968,1.03174) (3.19968,1.02835) (3.23968,1.02462) (3.27967,1.02055) (3.31967,1.01610) (3.35966,1.01128) (3.39966,1.00605) (3.43966,1.00040) (3.47965,0.99432) (3.51965,0.98777) (3.55964,0.98073) (3.59964,0.97318) (3.63964,0.96509) (3.67963,0.95641) (3.71963,0.94713) (3.75962,0.93718) (3.79962,0.92655) (3.83962,0.91516) (3.87961,0.90298) (3.91961,0.88994) (3.95960,0.87597) (3.99960,0.86100) (4.03960,0.84493) (4.07959,0.82769) (4.11959,0.80914) (4.15958,0.78918) (4.19958,0.76764) (4.23958,0.74437) (4.27957,0.71916) (4.31957,0.69179) (4.35956,0.66197) (4.39956,0.62938) (4.43956,0.59361) (4.47955,0.55417) (4.51955,0.51045) (4.55954,0.46167) (4.59954,0.40681) (4.63954,0.34456) (4.67953,0.27310) (4.71953,0.18987) (4.75952,0.09114) (4.79952,-0.02894) (4.83952,-0.18017) (4.87951,-0.38100) (4.91951,-0.67293) (4.95950,-1.18816) (4.99950,-4.66037)};
\draw[very thick,Teal] plot coordinates {(0.00000,0.25000) (0.04000,0.77472) (0.07999,0.95786) (0.11999,1.08321) (0.15998,1.18044) (0.19998,1.26056) (0.23998,1.32903) (0.27997,1.38897) (0.31997,1.44239) (0.35996,1.49062) (0.39996,1.53462) (0.43996,1.57509) (0.47995,1.61258) (0.51995,1.64750) (0.55994,1.68018) (0.59994,1.71090) (0.63994,1.73988) (0.67993,1.76730) (0.71993,1.79331) (0.75992,1.81806) (0.79992,1.84164) (0.83992,1.86417) (0.87991,1.88572) (0.91991,1.90636) (0.95990,1.92618) (0.99990,1.94521) (1.03990,1.96352) (1.07989,1.98115) (1.11989,1.99814) (1.15988,2.01453) (1.19988,2.03035) (1.23988,2.04563) (1.27987,2.06039) (1.31987,2.07468) (1.35986,2.08850) (1.39986,2.10187) (1.43986,2.11482) (1.47985,2.12737) (1.51985,2.13952) (1.55984,2.15130) (1.59984,2.16271) (1.63984,2.17378) (1.67983,2.18450) (1.71983,2.19489) (1.75982,2.20497) (1.79982,2.21473) (1.83982,2.22418) (1.87981,2.23334) (1.91981,2.24221) (1.95980,2.25080) (1.99980,2.25911) (2.03980,2.26714) (2.07979,2.27491) (2.11979,2.28240) (2.15978,2.28964) (2.19978,2.29661) (2.23978,2.30333) (2.27977,2.30979) (2.31977,2.31600) (2.35976,2.32196) (2.39976,2.32766) (2.43976,2.33311) (2.47975,2.33831) (2.51975,2.34326) (2.55974,2.34795) (2.59974,2.35239) (2.63974,2.35658) (2.67973,2.36050) (2.71973,2.36416) (2.75972,2.36756) (2.79972,2.37069) (2.83972,2.37354) (2.87971,2.37612) (2.91971,2.37842) (2.95970,2.38042) (2.99970,2.38213) (3.03970,2.38354) (3.07969,2.38464) (3.11969,2.38542) (3.15968,2.38587) (3.19968,2.38598) (3.23968,2.38574) (3.27967,2.38513) (3.31967,2.38415) (3.35966,2.38278) (3.39966,2.38100) (3.43966,2.37879) (3.47965,2.37613) (3.51965,2.37301) (3.55964,2.36940) (3.59964,2.36527) (3.63964,2.36060) (3.67963,2.35535) (3.71963,2.34950) (3.75962,2.34299) (3.79962,2.33580) (3.83962,2.32787) (3.87961,2.31915) (3.91961,2.30958) (3.95960,2.29910) (3.99960,2.28764) (4.03960,2.27511) (4.07959,2.26142) (4.11959,2.24645) (4.15958,2.23010) (4.19958,2.21221) (4.23958,2.19261) (4.27957,2.17113) (4.31957,2.14752) (4.35956,2.12152) (4.39956,2.09280) (4.43956,2.06097) (4.47955,2.02554) (4.51955,1.98590) (4.55954,1.94130) (4.59954,1.89072) (4.63954,1.83287) (4.67953,1.76594) (4.71953,1.68741) (4.75952,1.59357) (4.79952,1.47861) (4.83952,1.33278) (4.87951,1.13772) (4.91951,0.85209) (4.95950,0.34395) (4.99950,-3.11933)};
\end{scope}
\fill[Rust] (2.67864,1.05) circle (2pt);
\node[Teal] at(3.4,2.95){$v=8$};\node[Rust] at(3.9,1.44){$v=v_*$};\node[Blue] at(.6,.12){\footnotesize $v=2$};

\end{scope}
\begin{scope}[shift={(7.35,.05)}]
\draw[->] (0,0)--(5.9,0) node[right] {$v$};
\draw[->] (0,-.3)--(0,3.7) node[above] {$B(v)_+$};

\draw[very thick,Blue] plot coordinates {(0.00000,0.00000) (0.05000,0.00000) (0.10000,0.00000) (0.15000,0.00000) (0.20000,0.00000) (0.25000,0.00000) (0.30000,0.00000) (0.35000,0.00000) (0.40000,0.00000) (0.45000,0.00000) (0.50000,0.00000) (0.55000,0.00000) (0.60000,0.00000) (0.65000,0.00000) (0.70000,0.00000) (0.75000,0.00000) (0.80000,0.00000) (0.85000,0.00000) (0.90000,0.00000) (0.95000,0.00000) (1.00000,0.00000) (1.05000,0.00000) (1.10000,0.00000) (1.15000,0.00000) (1.20000,0.00000) (1.25000,0.00000) (1.30000,0.00000) (1.35000,0.00000) (1.40000,0.00000) (1.45000,0.00000) (1.50000,0.00000) (1.55000,0.00000) (1.60000,0.00000) (1.65000,0.00000) (1.70000,0.00000) (1.75000,0.00000) (1.80000,0.00000) (1.85000,0.00000) (1.90000,0.00000) (1.95000,0.00000) (2.00000,0.00000) (2.05000,0.00000) (2.10000,0.02451) (2.15000,0.07102) (2.20000,0.11783) (2.25000,0.16493) (2.30000,0.21232) (2.35000,0.25996) (2.40000,0.30787) (2.45000,0.35603) (2.50000,0.40443) (2.55000,0.45306) (2.60000,0.50191) (2.65000,0.55098) (2.70000,0.60026) (2.75000,0.64974) (2.80000,0.69941) (2.85000,0.74927) (2.90000,0.79932) (2.95000,0.84954) (3.00000,0.89994) (3.05000,0.95050) (3.10000,1.00122) (3.15000,1.05210) (3.20000,1.10313) (3.25000,1.15431) (3.30000,1.20563) (3.35000,1.25709) (3.40000,1.30869) (3.45000,1.36042) (3.50000,1.41227) (3.55000,1.46425) (3.60000,1.51636) (3.65000,1.56858) (3.70000,1.62091) (3.75000,1.67336) (3.80000,1.72591) (3.85000,1.77858) (3.90000,1.83134) (3.95000,1.88421) (4.00000,1.93718) (4.05000,1.99024) (4.10000,2.04340) (4.15000,2.09664) (4.20000,2.14998) (4.25000,2.20340) (4.30000,2.25691) (4.35000,2.31051) (4.40000,2.36418) (4.45000,2.41793) (4.50000,2.47176) (4.55000,2.52567) (4.60000,2.57965) (4.65000,2.63371) (4.70000,2.68783) (4.75000,2.74202) (4.80000,2.79629) (4.85000,2.85061) (4.90000,2.90501) (4.95000,2.95946) (5.00000,3.01398)};

\draw[Rust,dashed] (2.07351,-.2)--(2.07351,3.35);
\node[below] at(2.07351,-.12){$v_*$};
\node[below] at(5,0){$10$};
\node[align=left,Blue] at(3.7,3.45){scalar witness};
\node[align=center,Teal] at(1,1.7){all matrix\\sizes};
\end{scope}
\end{tikzpicture}
\caption{Left, the gain after charging the mass reserved for the return, for three normal likelihoods. At the first contact the test moves a positive fraction of its mass. Right, the positive part of the optimized gain. The horizontal coordinate adds across independent weak observations. The plotted values are numerical.}\label{curves}
\end{figure}

Here is a version allowing infinite second moments of the rows. Put $\psi(t)=t\log t-t+1$. For a triangular array of independent stationary updates let $A$ denote their simultaneous product. In coordinate $i$ use $h_i(x)=\int\psi(k_{i,x})\dd\mu_i$. Essential suprema below use the corresponding coordinate laws.
\begin{maintheorem}\label{normal}
Suppose $\max_i\sup_x h_i(x)\to0$ and for every $\epsilon>0$
\[
 \sum_i\sup_x\int_{|k_{i,x}-1|>\epsilon}\psi(k_{i,x})\dd\mu_i\to0 .
\]
Put $V=2\sum_i\sup_x h_i(x)$. If $\limsup V<v_*$, then $c(A)\le0$ eventually. If $\liminf V>v_*$, then $c_1(A)>0$ eventually.
In particular for identical channels with $\Delta=\sup h(x)\downarrow0$ positive and the displayed one-coordinate tail $o(\Delta)$, the first tensor power with $c>0$ satisfies
\[
                   n_*\sim v_*/(2\Delta)
\]
both for scalar tests and for the supremum over matrix sizes.
\end{maintheorem}

For example a binary symmetric channel with correlation $\theta$ has $2\Delta\sim\theta^2$. Its first power with rate below one is asymptotic to $v_*/\theta^2$, even though the centred operator norm of the simultaneous jump is only $|\theta|$.

\section{The quartic profile}
Fix $b\in\R$. Write $\pi_b(dx)\propto e^{bx^2/2-x^4/12}\dd x$ and $\mu_h(dx)\propto e^{hx}\pi_b(dx)$. For any law $\nu$ below write $\sigma_\nu^2$ for its variance and
\[
 I_\nu(m)=\sup_{\xi\in\R}\left\{\xi m-\log\E_\nu e^{\xi(X-\E_\nu X)}\right\}.
\]
For $T>0$ and a family $\mathcal P$ of such laws define
\begin{equation}\label{formula}
 C_T(\mathcal P)=
 \sup_{\alpha_j,\nu_j,m_j}
 \frac{ B(T\sum_j\alpha_j\sigma_{\nu_j}^2 m_j^2)_+ }
      {\sum_j\alpha_j I_{\nu_j}(m_j)} .
\end{equation}
Use finite probability lists, $\nu_j\in\mathcal P$, $m_j\in\R$ and positive finite denominator. Repetition of a law is allowed. The notation $x_+$ means $\max(x,0)$.

\begin{maintheorem}\label{quart}
Independently in each coordinate observe $\sqrt s X+G$ with independent standard normal noise and resample $X$ from its posterior. Let $A_n$ be the simultaneous jump. For $n\to\infty$, $ns^2\to T\in(0,\infty)$ and any positive integer sizes with $\log d_n=o(n)$,
\begin{align}
 n\sup_{\nu_i=l_i\pi_b} c_{d_n}(A_n)&\longrightarrow
                 C_T(\{\mu_h:h\in\R\}),\label{joint}\\
 n\,c_{d_n}(A_n\text{ on }\pi_b^{\otimes n})&\longrightarrow
                 C_T(\{\pi_b\}).\label{bare}
\end{align}
The factors $l_i$ are separate normalized log-concave functions and may include interval restrictions. Both constants are finite and positive. One term suffices in \eqref{formula} and the first value is strictly larger than the second for every $T>0$. For a fixed linear field the limit is $C_T(\{\mu_h\})$.
\end{maintheorem}

The size enters through the entropy of a quantum register. A short record of the input will make a typical fixed set of coordinates nearly independent of that register and of one another. The sign test of Theorem~\ref{row} applies with no restriction on this entropy. A quartic law has unbounded rows, and a scalar witness can change the means in a positive fraction of the coordinates. The cost of this change, measured by $I_\nu$, is essential in \eqref{formula}. The proof below first separates high eigenvalues of the input. It then replaces a dependent law on these inputs by a mixture of independent laws at the output.

\section{An inequality for matrix mixtures}
We give the details of a comparison used for small-precision quartic jumps in \cite{sharp}. It will be used here for unrelated rows of a channel. All operator integrals are on finite-dimensional spaces. Write $J(U,V)=(D(U\Vert (U+V)/2)+D(V\Vert (U+V)/2))/2$.

\begin{lemma}\label{mix}
Suppose $0\preceq B\preceq M$, $B=\int T_z\dd m(z)$ with $T_z\succeq0$, and $r_z$ are scalar likelihood ratios of finite second moment on a common probability space. Put $Y=M-B+\int r_z T_z\dd m(z)$. Then
\begin{equation}\label{mixineq}
 H(Y)-D(M\Vert M-B)-\Tr B\le\int\bfun(r_z)\Tr T_z\dd m(z).
\end{equation}
\end{lemma}
\begin{proof}
Work on the range of $M$ and assume $M-B\succ0$. With $f(t)=t-\log(1+t)$, diagonal integration gives
\[
 D(V\Vert W)=\int_0^\infty\Tr f((W+u)^{-1/2}(V-W)(W+u)^{-1/2})\dd u .
\]
Indeed integrate the first-order remainder of $-\log\det$ up to a common upper endpoint, then send that endpoint to infinity. A scalar added to a matrix denotes that multiple of the identity. Set $T_u=(M+u)^{-1/2}T(M+u)^{-1/2}$, also writing $(T_z)_u$.

In the eigenbasis of $B_u$ on its range, at eigenvalue $t$ the term for the second divergence is $d(t)=t/(1-t)+\log(1-t)$ by congruence of the pencil. For the first divergence we may average $f(t(r_z-1))$ with weights $((T_z)_u)_{jj}/t$ for each eigenvalue $t=t_j$, giving an upper bound after summation. Here is the determinant step. For a simple family take effects $E_i=B_u^{-1/2}(T_i)_u B_u^{-1/2}$, with masses included, and factor $B_u$ from the determinant, leaving $D_0+\sum r_i E_i$ with $D_0=B_u^{-1}-I$. Use the isometry with rows $E_i^{1/2}$, extend $D_0$ by $LI$ on the orthogonal complement and apply Golden--Thompson to the negative multiple $-v$ of the extended matrix plus $\bigoplus r_i I$. Letting $L\to\infty$ gives
\[
 \Tr e^{-v(D_0+\sum r_iE_i)}
       \le\sum_{j,i}(E_i)_{jj}e^{-v((D_0)_{jj}+r_i)}
\]
by the Schur complement at bounded eigenvalues. Integrate the difference from the common reference exponential against $\dd v/v$ to compare the negative log determinants. Linear terms agree. Simple approximation, or truncation and uniform quantization of $r_z$ at each outcome, gives the integral version.

For $0<t<1$ put $W_r(t)=\E f(t(r-1))-d(t)$. Its positive set is an initial interval or empty. Indeed at $y=t/(1-t)$ it equals $2\log(1+y)-y-\E\log(1+yr)$ with derivative
\[
 \frac y{1+y}\left(\E\frac{(1+y)r^2}{1+yr}-2\right).
\]
The expectation decreases to one since its derivative is $\E(1-r)r^2/(1+yr)^2\le0$ by monotonicity of $r/(1+yr)$. Differentiating the quotient in \eqref{beta} now gives
\begin{equation}\label{signid}
          \int_0^1 [W_r(t)]_+\frac{\dd t}{t^2}=1+\bfun(r).
\end{equation}
The quotient has derivative $W_r(w)/w^2$ and limit $-1$ at zero.

Finally for nonnegative $g$ vanishing at the endpoints,
\[
 \int_0^\infty\Tr T_u g(B_u)\dd u
       =\int_0^1\Tr(T\ind_{B-tM>0})g(t)\frac{\dd t}t .
\]
Indeed the integral in $u$ of the number of eigenvalues above $t$ equals $\Tr(B-tM)_+/t$ by congruence. Integrate against compactly supported continuous $g(t)$, then differentiate in $B$ along $T$ using the trace of a primitive of $g$. Only finitely many $t$ have a zero eigenvalue in $B-tM$ and the integrands on compact subintervals admit bounded difference quotients after taking the trace. Extend by equality of measures. Use this identity with $g(t)=[W_{r_z}(t)]_+/t$, discard the projection by positivity, and apply \eqref{signid}. This gives \eqref{mixineq}.
\end{proof}

\section{Separating the eigenvalues of the mean}
We shall estimate errors relative to $S=\E J(F,M)$. Write
\[
 \|Z\|_M^2=\int_0^\infty\Tr Z_u^2\dd u
 =\sum_{ij}|Z_{ij}|^2\,\frac{\log m_i-\log m_j}{m_i-m_j}
\]
for Hermitian $Z$ in the eigenbasis of $M\succ0$, with the continuous convention at equal eigenvalues. This is the Hessian of $\Tr M\log M$. For $V\succeq0$, $D(V\Vert M)\le\|V-M\|_M^2$ by integrating the Hessian on the segment, where the metric is bounded above by $(1-t)^{-1}$ times the initial one. Monotonicity of this metric in its base follows by contraction in the resolvent integral.

We use also the following continuity observation. For any matrix fields $V,W\succeq0$, if the expectations of both squared distances from $M$ in this norm are $O(S_0)$ and $\E\|V-W\|_M^2=o(S_0)$, then their expected divergences to $M$ differ by $o(S_0)$. First replace $V$ by $(1-\delta)V+\delta M$ and do the same for $W$. This loses a relative $o_\delta(1)$ uniformly. Indeed Frenkel's formula \cite[Theorem 6]{fr} writes $D(V\Vert M)$ as the integral of $\psi(v)$ against the measure with call function $\Tr(V-uM)_+$. Its mass is $\Tr M$ and its first moment $\Tr V$. Under this replacement $v$ changes to $(1-\delta)v+\delta$. The scalar ratio tends uniformly to one by examination at zero, one and infinity. For the regularized fields integrate the Hessian bound $\delta^{-1}$ times the initial metric, starting the gradient at $M$, and apply Cauchy--Schwarz. The assertion follows by letting $\delta$ decrease.

For a measurable set $E$ of inputs write
\[
 Z(y)=\int_E(k_x(y)-1)(F(x)-M)\dd\mu(x),\qquad
 K_2=\sup_{x\in E}\int (k_x-1)^2\dd\mu,\quad \lambda=\|A\|_{L^2_0}.
\]
The following bounds also hold with $k_x-1$ replaced by any kernel $h(x,y)$, using its full $L^2$ operator norm and squared row norm.
\begin{lemma}\label{bands}
One has $\E\|Z\|_M^2\le C(\lambda^2+K_2)S$. For $L\ge2$, the part of this sum with $|\log m_i-\log m_j|>2L$ is at most
\[
                            C(\lambda^2+e^{-L}K_2)S .
\]
Here and below $C$ in estimates denotes a finite constant independent of matrix size.
\end{lemma}
\begin{proof}\prf{bands}
Put $D_x=F(x)-M$, $P=(F(x)+M)/2$. At each scale $u$ split
\[
 T(x,u)=\tfrac12 D_x(P+u)^{-1}D_x,\qquad D_x=(D_x-T)+T .
\]
In the coordinates normalized by $M+u$, if $d=(D_x)_u$, the first term becomes $2d/(2+d)$. Its squared Hilbert--Schmidt norm integrated over $u$ is at most $C J(F(x),M)$. Indeed the two relative eigenvalues of the pencils with base $P+u$ are $1\pm d/(2+d)$ in spectral notation, and $f(v)+f(-v)\ge v^2$. The part of the assertion for $D_x-T$ follows by applying the operator norm entry by entry.

The other term is positive and $T\preceq2P$, since $-2P\preceq D_x\preceq2P$. The estimate needed on its larger eigenvalue side is
\begin{equation}\label{half}
 \sum_i\int_0^{m_i} \frac{T(x,u)_{ii}}{m_i+u}\dd u
                       \le C D(M\Vert P).
\end{equation}
In an eigenbasis of $P$ with eigenvalues $p_l$ the contribution of the pair $i,l$ is at most its squared overlap times
$2(p_l-m_i)^2\log(1+m_i/p_l)/m_i$.
For $p_l\le2m_i$ this is bounded by $C m_i\psi_0(p_l/m_i)$ with $\psi_0(z)=z-1-\log z$, by the limits at zero and one. For $p_l>2m_i$ use $\log(1+m_i/p_l)\le m_i/p_l$. Summing proves \eqref{half} by expanding the trace in the two bases.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.91cm,y=.82cm]
\draw[->] (0,0)--(12.6,0) node[right] {$\log u$};
\fill[PaleRust] (1,0.1)rectangle(3.8,1.85);
\fill[PaleTeal] (3.8,.1)rectangle(11,1.85);
\foreach \x/\lab in {1/{m_j},3.8/{e^L m_j},11/{m_i}}{
\draw[Ink] (\x,-.12)--(\x,1.95);
\node[below] at(\x,-.14) {$\lab$};}
\node[Rust,align=center] at(2.4,.96){omit\\length $L$};
\node[Teal,align=center] at(7.4,.98){$\displaystyle\frac{m_j}{m_j+u}\le e^{-L}$\\[3pt]charge row $i$ by \eqref{half}};
\draw[<->,very thick,Blue] (1,2.35)--node[above] {$\log(m_i/m_j)>2L$} (11,2.35);
\end{tikzpicture}
\caption{For two separated eigenvalues at least half the logarithmic interval is available. Throughout the retained part the small eigenvalue makes the column cheap, and the large eigenvalue permits the integrated bound in the row. This is why no condition number appears.}
\end{figure}

At fixed $u$ put $T_u=(M+u)^{-1/2}T(x,u)(M+u)^{-1/2}$. For a column projection $Q$ with $QM_u Q\preceq aQ$, Cauchy--Schwarz in the factorization by $T_u^{1/2}$ gives
\[
 \E_y\Big\|\mathbf e_i^*\int h(x,y)T_u Q\dd\mu(x)\Big\|^2
          \le 2a K_2 \int (T_u)_{ii}\dd\mu(x)
\]
using $\int T_u\dd\mu\preceq2M_u$ and restricting the integrals to the selected inputs. Here $h=k-1$ in the original assertion. For $m_i>e^{2L}m_j$ integrate only over $e^L m_j\le u\le m_i$, grouping all eligible columns at each $u$. This retains at least a numerical fraction of the full weight in the metric, since the integrand $1/((m_i+u)(m_j+u))$ is at least $1/(4m_i u)$ there. Apply the display with $a=e^{-L}$ and \eqref{half}. For the full bound one can retain $m_i/2\le u\le m_i$ for ratios between one and $e^4$, using $a=1$, and the preceding estimate at $L=2$ otherwise. Symmetry finishes the proof.
\end{proof}

\section{Entropy truncation and the reverse divergence}
Here we give a common reduction for the three theorems. The measure $\mu$, the channel and the test may change along a sequence. All $o(1)$ bounds will be relative to specified costs. We normalize $\Tr M=1$ and use only tests with $N(F)\ge0$ and $H(F)>0$. Then
\begin{equation}\label{charge}
                        S\le2 H(AF).
\end{equation}
Indeed $\sqrt J$ is a metric \cite{vi}, and $2J(U,V)\le D(U\Vert V)$ by minimization at the midpoint. Apply the triangle inequality through $AF$ and square. We write $S_0=S$ for Theorem~\ref{row}, and $S_0=H(F)/n$ for Theorem~\ref{quart}.

\subsection{Discarding inputs and parts of rows}
For any Hermitian $Z$ put
\[
 \mathcal T(Z)=\int_0^\infty\Tr(Z-uM)_+\frac{\dd u}{1+u}
        +2\int_0^1\Tr(-Z-uM)_+\dd u .
\]
This is convex. Frenkel's formula with the second weight $1/(1-u)$ gives $D(M+Z\Vert M)$ for $M+Z\succeq0$. Our weight gives an upper bound by the scalar inequality $\psi(v)\le(1-v)^2$ on $[0,1]$. We use two elementary estimates, with $\delta>0$ fixed. If
$Z(y)=\int h(x,y)(F(x)-M)\dd\mu(x)$ and $\int |h|\dd\mu(x)\le2$, put $d=|h|$ and $W_x=\int d(\log(1+d)+\min(1,d))\dd\mu(y)$. Then
\begin{align}
 \E\mathcal T(Z/\delta)&\le C_\delta\int W_x J(F(x),M)\dd\mu(x),\label{test1}\\
 \E\mathcal T(Z/\delta)&\le C_\delta S\iint d^2 L_x\dd\mu(x)\dd\mu(y)
       + C_\delta\int\frac{W_x}{\log L_x}D(F(x)\Vert M)\dd\mu(x)\label{test2}
\end{align}
for arbitrary finite $L_x\ge4$.

To check both estimates let $v_x$ be the decreasing quantile with call function $\Tr(F(x)-tM)_+$. For an effect $E$ of mass $a=\Tr EM$, $\Tr EF(x)$ lies between the integrals of $v_x$ on the last and first $a$ units by the variational formula for the positive part. Write $b_x=|v_x-1|\ind_{v_x\le L_x}$ and $B_x=\int_{v_x>L_x} v_x$. The scalar integral representation gives
\[
   \int b_x^2/L_x+B_x\le C J(F(x),M),\qquad
       B_x\log L_x\le C D(F(x)\Vert M).
\]
For the first inequality apply Frenkel to the two divergences to the midpoint, whose pencils are linear combinations of $F(x),M$, then use the scalar formula for $J(v,1)$ at one and infinity. In testing either sign against threshold $u$, the region $d\le\delta u/4$ costs at most $ua/2$ after division by $\delta$. The bounded parts of the remaining quantiles cost at most the integral on the first $a$ units of
$g(t)=\delta^{-1}\int d(b_x(t)+b_x(1-t))\dd\mu(x)$.
Thus after maximizing and integrating, the cost is bounded by $C\int g^2$ and $C_\delta\int W_x B_x\dd\mu(x)$, the latter after integration over $y$. Use Cauchy--Schwarz with weights $L_x$ for \eqref{test2}. For \eqref{test1} take $L_x=4$, use $\int(1+d)\dd\mu(x)\le3$ and $d^2/(1+d)\le C d(\log(1+d)+\min(1,d))$.

We will compare positive fields $V,W$ to the same $M$. If $\E \mathcal T((V-W)/\delta)$ is arbitrarily small relative to $S_0$ for each fixed $\delta$, their expected divergences differ by an arbitrarily small multiple of $S_0$ provided one is $O(S_0)$. Indeed on the negative side omit $1-\gamma<u<1$ in Frenkel's formula at cost at most $C\gamma$ times the divergence, by the scalar formula on $v<\gamma<1/2$. Split each remaining threshold into $(1-\delta)u$ for $W-M$ and $\delta u$ for the difference. Subadditivity and change of variables give
\[
 (1-C\gamma)\E D(V\Vert M)
 \le\frac{1+\delta/\gamma}{1-\delta}\E D(W\Vert M)
      +C_\gamma\E\mathcal T((V-W)/\delta).
\]
For the reverse comparison the error changes sign. We always estimate both signs by the same bounds. These arguments also apply after pinching in the eigenbasis of $M$ by convexity and unitary averaging.

Under \eqref{ui} use $k'=k\wedge K$ with $K$ large. The omitted $h=k-k'$ has arbitrarily small $\sup W_x$ by \eqref{ui}. With $h=k-1$, $W_x\le C\int\psi(k_x)$, by scalar comparison. Thus $H(AF)=O(S)$. In the quartic case we will use $k'=k\ind_E$ for a set of inputs $E$ specified below. In both cases we have
\begin{enumerate}[label=(\roman*)]
\item $H(AF)+S\le C S_0$ and $\lambda=\|A\|_{L^2_0}\to0$.
\item For $h=k-k'$ the two errors just discussed are arbitrarily small compared with $S_0$ by first choosing the cutoff large. The rows of $k'$ have bounded second moments for fixed cutoff. The operator norm of $k'-1$ can be made arbitrarily small. For the cap this follows from the Schur test, since the omitted row mass tends uniformly to zero and the omitted column mass is at most one.
\end{enumerate}
Use
\[
 V=M+\int k'_x(F(x)-M)\dd\mu(x)\succeq0.
\]
Its expected divergence to $M$ differs from $H(AF)$ by arbitrarily little on this scale.

\subsection{Pinching and charging}
We detail the order of the cutoffs, as a bound depending on the least eigenvalue would change the conclusion. For any fixed accuracy $\epsilon>0$ we may pinch into blocks of $M$ with eigenvalue ratios bounded by a fixed $R$ so that
\begin{equation}\label{pin}
                 H(AF)\le H(A\mathcal P F)+\epsilon S_0 .
\end{equation}
Indeed use the above comparison for $V$ and its pinching. Regularize $V$ toward $M$ by a small fixed fraction $\delta$, at uniformly small relative error as in Section 4. Loss of divergence on pinching the regularized field is its divergence to its pinching, by the trace identity. This is at most $\delta^{-1}\E\|V-\mathcal P V\|_M^2$ by the Hessian bound. Apply Lemma~\ref{bands} with kernel $k'-1$ on all inputs, since the integral of $F-M$ vanishes. The proof of that lemma needs only the full operator norm for a general kernel, regardless of row means. Choose the cutoff to make the operator contribution small, then choose $L$ large for the remaining distant terms. Pinch according to intervals of length $\log R$ in $\log m_i$ with uniformly random origin modulo that length. A pair at distance at most $2L$ is cut with probability at most $2L/\log R$. The full bound in the lemma proves \eqref{pin} for some origin by increasing $R$.

Pinching decreases the reverse divergence by joint convexity. From now on denote the pinched test by $F'$ and put $G=AF'$. In each block write $a$ for the largest eigenvalue of $M$. Let $Q(x)$ project in each block to eigenvalues of $F'(x)$ above $Da$, with $D>4$ large and fixed. Write
\[
 T_x=Q(x)F'(x),\qquad B=\E T_x,\quad l=\Tr B,\qquad U_x=F'(x)-T_x .
\]
The scalar test $Q(x)$ in the Jensen--Shannon divergence, or its positive trace part formula, gives
\[
       l\le C S,\quad \E\Tr Q M\le l/D,\qquad
       \E\|U_x-M\|_M^2\le C_{D,R} S .
\]
For the last assertion, split the outcomes into the two orthogonal compressions at $Q$. In the low compression the midpoint is bounded by $(D+1)aI$, so the trace Hessian gives a lower bound on $J$ by a numerical multiple of the squared Hilbert--Schmidt difference divided by $(D+1)a$. The remaining rows and columns of $U_x-M$ are those of $-M$ and their squared norm divided by $a$ is at most $2\Tr QM$. Sum the estimates using $M\succeq(a/R)I$ in each block. The bound on $l$ follows also by measuring the two masses on $Q$, of ratio at least $D$.

For $0<\delta<1$ put $B'=(1-\delta)B$. We claim
\begin{equation}\label{reverse}
 \E D(G\Vert F')\ge D(M\Vert M-B')+\Tr B'-o_D(1)S_0
\end{equation}
for fixed $\delta$ as $D\to\infty$. The measured output mass $c=\E\Tr QG$ is $o_D(S_0)$ by testing in $H(G)$ with $(\log D)Q/2$. Indeed $tc\le H(G)+(e^t-1)l/D$ at $t=(\log D)/2$. Pinch at $Q$ pointwise, then average each compression. The high part costs at least $(1-e^{-t})l-tc$ for any fixed $t>0$, hence at least $(1-\delta)l-o_D(S_0)$. The low part costs at least $D(M-C_0\Vert M-B)$, where $C_0=M-\E(I-Q)G(I-Q)$. Increasing the second argument to $M-B'$ costs at most $\delta l$ by log monotonicity. More precisely, the tangent inequality in the first argument gives
\[
 D(M-C_0\Vert M-B)\ge D(M\Vert M-B')-\delta l-\Tr C_0 W,\qquad
 W=\log M-\log(M-B').
\]
Use the high part with arbitrarily small $e^{-t}$ to recover \eqref{reverse}. Here $0\preceq W\preceq|\log\delta|I$ and $\Tr MW=D(M\Vert M-B')+\Tr B'\le C_\delta l$. The last inequality follows by integrating the derivative of $-\Tr M\log(M-tB)$, namely $\Tr B\,\mathrm D\log_{M-tB}[M]\le\Tr B/(1-t)$. Thus $|\Tr C_0W|\le2\sqrt{c\Tr MW^2}+c\|W\|_{\op}=o_D(S_0)$ by Cauchy--Schwarz.

\subsection{The remaining positive part}
After choosing the pinching and $D$ we may use a fresh, larger cutoff in $k'$. By the error comparison we can replace $G$ in its divergence by
\[
    M+\int(k'_x-1)(T_x+U_x-M)\dd\mu(x).
\]
The $U_x-M$ term has expected squared metric norm at most $C_{D,R}S\|k'-1\|_{\op}^2$. It may be made arbitrarily small, and removing it leaves the positive matrix $Y=M-B+\int k'_xT_x\dd\mu(x)$. To justify continuity here without any dependence on the new row bound, one may use the testing comparison above. For Hermitian $Z$, $\mathcal T(\pm Z)\le C\|Z\|_M^2$. Indeed for the signed pencil $Z-tM$ the measure with call $\Tr(Z-tM)_+$ has second moment $\|Z\|_M^2$, by twice differentiating Frenkel's formula at $M$ along $Z$ (the measure has bounded support for each fixed matrix). Integrate the two traces with weights bounded by two.

For the capped channel in \eqref{ui}, complete each row to $r_x=k'_x+1-\int k'_x\dd\mu$. The change in $Y$ lies between zero and $o_K(1)B$, with squared metric norm $o_K(1)l$ since $\|B\|_M^2\le\Tr B$ for $B\preceq M$. The latter follows from $\mathrm D\log_M[B]\preceq I$. Write $Y_r=M-B+\int r_xT_x\dd\mu(x)$. For the quartic case use the variant below in which only $x\in E$ enter the mixture.

In either case we can replace $Y_r$ by $(1-\delta)Y_r+\delta M$, to match \eqref{reverse}, at a relative error tending to zero with $\delta$. For consistency first take the required accuracy and pinching, then the small regularization $\delta$ in \eqref{reverse}, then $D$, then the fresh cutoff, then take the sequence limit. When a portion of $B$ is omitted, decreasing $B'$ in the right side of \eqref{reverse} is valid since that side equals $\Tr M W$ before its error.

\begin{proof}[Proof of Theorem~\ref{row}]\prf{row}
Suppose $b(A)\le-\alpha<0$. Under \eqref{ui} the capped and completed rows have $\bfun(r_x)\le-\alpha/2$ for all sufficiently large cutoffs. To see uniformity, write the first term in \eqref{beta} using $\psi$. Then $\psi(1-w+wr)/w\le\psi(r)$, and uniform integrability and bounded-part continuity give convergence uniform in $w$ including zero. The term $\log(1-w)/w$ excludes a neighbourhood of one. Lemma~\ref{mix} and the reduction give $N(F)\le-\alpha(1-\delta)l/2+\epsilon S$ for arbitrary accuracy. But $l$ must be at least a fixed positive multiple of $S$: \eqref{charge}, \eqref{pin} and the same approximation give
\[
 S/2\le H(AF)\le\epsilon S+(1-\delta)\int\Tr T_x\,\E\psi(r_x)\dd\mu(x)
\]
by joint convexity. Row entropies stay bounded under \eqref{ui}. This contradicts nonnegative $N$ for small enough accuracy.

If $b(A)\ge\alpha>0$, choose a row and $w$ with quotient above $\alpha/2$. We may replace this row by the output $r=Ag$ of a bounded scalar density retaining a fixed positive margin. Indeed choose a rational $w$ on a positive measure set, then a bounded test in the entropy variational formula giving this margin on a smaller positive set, using a countable generating algebra. Use the normalized indicator of this set for $g$. The possible $w$ stay in a compact subinterval by the uniform estimates just used. With $q=1-w+wr$ use the test $f=(1-w)q+wg$. Then
\[
      N(f)\ge\log(1-w)+\E(Af)\log q
           \ge\log(1-w)+H(q)-o(1).
\]
Indeed $Aq-1\to0$ in $L^1$ by truncating $q$ and using \eqref{ui}. To pair with $\log q$, only a lower bound is needed: truncate the logarithm above, using uniform integrability of $q\log q$ and its uniform positive lower bound for $q$. This proves positivity. On events shrinking to zero use half their normalized indicator plus half the constant one. Then $N\ge-\log 2$ while the entropy diverges, proving the last assertion.
\end{proof}

\section{Weak products and observation noise}
\begin{proof}[Proof of Theorem~\ref{normal}]\prf{normal}
The function $B$ is continuous by uniform integrability on bounded variance intervals. It starts at $-1$ and tends to infinity, since at any fixed $w$ the mixture entropy is at least $wv/2-H_{\rm bin}(w)$, by retaining the binary mixing variable then dropping it at cost at most its entropy. It is increasing strictly wherever it exceeds $-1$. Indeed likelihood ratios at larger variances multiply by independent nonconstant mean-one lognormal variables. At an interior optimizer use strict convexity. Existence of this optimizer when $B>-1$ follows from the two endpoint limits in \eqref{beta}. This proves uniqueness of $v_*$.

First take bounded $V$. For any sequence of product rows pass to a subsequence with $2\sum_i h_i(x_i)\to v$. Under the product reference law their likelihood ratios converge in distribution to $R_v$. Here are details accounting for zero or heavy entries. With $u_i=k_{i,x_i}-1$ choose a cutoff $\epsilon\downarrow0$ slowly so that the sums of the tail probabilities and tail absolute first moments tend to zero, by the hypothesis and scalar comparison for each fixed cutoff. On the retained set $\psi(1+u_i)=(1+O(\epsilon))u_i^2/2$. The centred truncated sum converges to a normal of variance $v$ by independence and bounded infinitesimal summands, and the sum of the squares tends to $v$ in probability by the fourth moment bound there. Taylor expansion of $\log(1+u_i)$ gives the assertion since the omitted events have vanishing total probability. The expected $\psi$ of the product is $\sum h_i(x_i)\to v/2=\E\psi(R_v)$, giving uniform integrability by convergence of the means. The sequential assertion gives the uniform row version by choosing near-worst rows. It gives also $b(A)-B(V)\to0$ by monotonicity and the uniform continuity argument for \eqref{beta}.

In each coordinate the centred operator norm tends uniformly to zero by the Schur test on $|k-1|$, using Pinsker's inequality in rows and a column integral at most two. The product norm on centred functions is the maximum of these norms by the orthogonal decomposition into constant and centred factors. Theorem~\ref{row} applies. For unbounded $V$ above threshold take an initial segment with total variance tending to a fixed value strictly between $v_*$ and the lower limit. Extra coordinates can be ignored. This same monotonicity sandwiches the first power between the powers at fixed distances either side of the threshold.
\end{proof}

\begin{theorem}\label{noise}
For a nonconstant signal $X$ of variance $V_X$ put $R=\operatorname*{ess\,sup}|X-\E X|$. Observe and draw afresh from the posterior in each coordinate. For independent repetitions, the first power with rate below one satisfies, in both conventions,
\[
\begin{array}{c|cc}
 & R<\infty & R=\infty\\\hline
 Y=G_b/(1+tX),\quad X\ge0&
 \displaystyle n_*\sim\frac{v_*}{b^2 V_XR^2 t^4}&
 \displaystyle n_*\sim\frac{v_*}{b^2 V_X t^2}\\[6pt]
 Y=tX+Z&
 \displaystyle n_*\sim\frac{v_*}{V_XR^2 t^4}&
 \displaystyle n_*\sim\frac{v_*}{V_X t^2}
\end{array}
\]
as $t\downarrow0$. Here $G_b$ has unit rate Gamma law of shape $b>0$ and $Z$ has density $e^{-|z|}/2$, independent of the signal. In the unbounded case assume $\E(X^2+X^b\log(2+X))<\infty$ for Gamma noise and an exponential moment of $|X|$ for Laplace noise.
\end{theorem}
\begin{proof}\prf{noise}
Let $l_x$ be the report likelihood against the pure noise law $\gamma$ and $m=\E l_X$. The return density satisfies
\[
 k_x(z)-1=\int(l_x-m)(l_z-m)m^{-1}\dd\gamma .
\]
For bounded signals divide by $t^2$ to obtain uniformly the limit
$J(x-\E X)(z-\E X)$ with $J=b$ or $1$. Indeed the first derivatives at zero are $x(b-y)$ and $x\operatorname{sgn}(y)$ off the origin. The Gamma difference quotients are dominated by $C(1+y)$ for bounded nonnegative signals with $1/m\le e^{tRy+t|\E X|y}$, and the Laplace ones are uniformly bounded. This proves the required row bounds and tail conditions.

For unbounded nonnegative signals put $L_y(z)=(1+tz)^b e^{-tyz}$ and $m_y=\E L_y(X)$. Uniformly in starting points $x$, use $y=G_b/(1+tx)$. A bounded interval of positive signal mass gives $m_y\ge c e^{-tC G_b}$. On $tz\le1$ the deviations of $L_y(z)$ and $m_y$ from one are bounded by $Ct(1+G_b)(1+z)$, by the mean value theorem on the truncated interval and the integrable tail. In particular the part of $m_y-1$ from $tX>1$ is $o(t^2)$ uniformly in $y$: use $(1+u)^b+1\le C u^{\max(2,b)}$ there. On bounded $z$, expansion followed by averaging gives
\[
   (k_x(z)-1)/t=b\frac{tx}{1+tx}(z-\E X)+o(1)
\]
uniformly in $x$. Indeed the expansion for $m_y$ follows by dominated convergence first at bounded $G_b$, then with the exponential envelope above. On $tz\le1$ the left side is bounded by $C(1+z)$, and on $tz>1$ use $k_x(z)\le C(1+tz)^b$. The integral of $\psi(k_x)$ on this tail is $o(t^2)$ since $u^b\log(1+u)\le C u^2$ there for $b<2$ and the logarithmic moment suffices otherwise. Thus $2\Delta\sim b^2 V_X t^2$, and the entropy tail outside any fixed neighbourhood of one is $o(t^2)$.

For the Laplace likelihood $e^{|y|-|y-tz|}$ the posterior ratio differs from one by at most $Ct(1+|z|)e^{t|z|}$ uniformly in $y$. Its first order term is $t(z-\E X)\operatorname{sgn}(y)$ uniformly away from zero for bounded $z$, by truncating the normalizer with the same envelope. The report density is at most $1/2$, so averaging yields $(k_x-1)/t=(z-\E X)\E\operatorname{sgn}(tx+Z)+o(1)$ in $L^2$ uniformly, with uniformly integrable squares. The essential supremum of the absolute sign expectation is one. This proves $2\Delta\sim V_X t^2$ and the tail condition, completing the proof.
\end{proof}

The same normal comparison has a conditional form. It is useful when later reports are chosen after seeing earlier ones.
\begin{corollary}\label{adaptive}
Consider stationary updates satisfying the first condition of \eqref{ui}. Under the reference output law let each row likelihood be a product of predictable successive likelihood ratios $1+u_j$, so $\E[u_j\mid\mathcal F_{j-1}]=0$. Allow finite horizons with zero increments after stopping. Assume $|u_j|\le\epsilon_n\to0$ and
$\sum_j \E[u_j^2\mid\mathcal F_{j-1}]\le v$ almost surely uniformly in the rows. If $v<v_*$ then eventually $c\le0$. If the variance sums converge in probability uniformly on sets of rows of positive measure to a constant $a>v_*$, then eventually $c_1>0$, provided the uniform variance bound is finite.
\end{corollary}
\begin{proof}
Complete each sum to $v$ with conditionally independent symmetric increments of size at most $\epsilon_n$, using the remaining variance at the end. Conditional Jensen increases the objective in \eqref{beta}. The squared likelihood has expectation at most $e^v$, by dividing successive squares by one plus the predictable variances. At deterministic limiting variance the log likelihood converges to $N(-v/2,v)$ since the sum of squares differs from the predictable sum by a martingale with variance at most $\epsilon_n^2 v$. For the linear sum, the product of its conditional characteristic functions at a fixed frequency $t$ is $\exp(-t^2v/2+o(1))$ by Taylor expansion. Dividing the successive characteristic exponentials by these factors gives a bounded complex martingale of mean one. The same proof uses convergence in probability to $a$ with the finite variance cap for the second assertion, without completing the sums. Apply Theorem~\ref{row}.
\end{proof}

\section{Quartic inputs near the transition}
We prove the two estimates needed to use the reduction for Theorem~\ref{quart}. We may centre each law separately because translation conjugates the update. Uniformly for the allowed factors we have
\begin{equation}\label{fourth}
                     \E e^{a|X|^4}\le C_b
\end{equation}
for a fixed $a>0$. Indeed before centring take an independent copy $X'$ and condition on $U=(X+X')/2$. The density of $V=(X-X')/2$ is proportional to
$e^{-v^4/6+bv^2} e^{-U^2v^2}l(U+v)l(U-v)$.
The last two factors together are even and decreasing on the positive axis. Conditional comparison and Jensen give \eqref{fourth}, for instance at $a=1/192$.

\begin{lemma}\label{local}
For the centred one-coordinate return, uniformly in priors and small $s$,
\begin{align}
 0\le k_x(z)&\le e^{Cs+sxz},&
 \int k_x^2\dd\mu&\le e^{C s^2(1+x^2)},\label{one}\\
 \|k_x-1-sxz\|_{L^p(\mu)}&\le C_p s^2(1+x^2)
               &&(|sx|\le1,\ 2\le p<\infty).\label{expansion}
\end{align}
Consequently $H(AF)\le C s^2H(F)$ for a single update and for any product of such updates, in arbitrary matrix size.
\end{lemma}
\begin{proof}
Use the Gaussian likelihood $e^{\sqrt s\, zy-sz^2/2}$ and Jensen in the denominator of the return integral for the first inequality. For the expansion put
\[
 f_z(u,s)=\frac{e^{uz-sz^2/2}}{\E e^{uX-sX^2/2}},\qquad
 k_x(z)=\E_G f_z(sx+\sqrt s G,s).
\]
The denominator is at least $e^{-Cs}$. The first four derivatives in $u$ and up to two in $s$ have $L^p(\mu)$ bounds $C_p\exp(C_p|u|^{4/3})$ by \eqref{fourth}, including mixed derivatives of these orders. Gaussian Taylor expansion at $u=sx$ therefore gives $f_z(u,0)+s(\partial_s+\partial_{uu}/2)f_z(u,0)+O_{L^p}(s^2)$. At $u=0$ the coefficient of $s$ is zero and $\partial_u f_z(0,0)=z$. Taylor expansion in $u$ proves \eqref{expansion}. Squaring the centred deviation gives \eqref{one} on $|sx|\le1$, and the exponential bound gives it elsewhere by \eqref{fourth}.

In \eqref{test2} take $L_x=4e^{ax^4/4}$, $h=k-1$. The first integral is $O(s^2)$ by \eqref{one}, and $W_x\le C\log\int k_x^2\le C s^2(1+x^2)$ by comparison with $\psi$ and Jensen under the row. This proves the single-coordinate bound since $S\le H(F)/2$. For the product telescope $H$ along the successive conditional means on the first $i$ coordinates. The $i$th output increment is bounded by the input-prefix average of the one-coordinate output entropy: conditioning that prefix on its reports averages the corresponding functions, so joint convexity applies. Summing gives the claim.
\end{proof}

It follows that $H(AF)+S\le C S_0$ for nonnegative numerator, and linearization gives $\lambda=O(s)$. Keep the inputs
\[
                     E=\{x:\sum x_i^4\le Ln\}
\]
for a large fixed $L$, using $k'=k\ind_E$ now for the product. On $E$, row second moments are bounded by a constant depending on $L$ by \eqref{one}. Outside, apply \eqref{test2} with $h=k\ind_{E^c}$ and $L_x=4\exp(a\sum x_i^4/4)$. The first double integral decays exponentially in $n$ for large $L$ by independence, \eqref{fourth} and \eqref{one}. In detail, the row exponent is at most $C(1+\sqrt{\sum x_i^4/n})$, absorbed by an additional $a\sum x_i^4/4$ and a constant. Use a further $a\sum x_i^4/2$ for the tail. Also $W_x\le C(1+\log\int k_x^2)$ for $h=k$, so on $E^c$ the ratio in the last integral is $O(1/(n\sqrt L))$. The omitted kernel changes the operator norm by $o(1)$ by its squared integral. 

For the fresh cutoff in the last part of the reduction write $B_0=\int_E T_x\dd\mu$. Use the identity
\begin{align*}
 M+\int_E k_x(F'-M)\dd\mu
  &= M-B_0+\int_E k_xT_x\dd\mu\\
  &\quad+\int_E(k_x-1)(U_x-M)\dd\mu-\int_{E^c}(F'-M)\dd\mu .
\end{align*}
The penultimate term has vanishing squared metric cost relative to $S_0$ by the operator bound and the last has arbitrarily small testing cost at fixed scale by \eqref{test2} with $h=\ind_{E^c}$ and the same $L_x$. Use convexity of $\mathcal T$ on the two errors. This proves the comparison to the positive first line without any lower bound on $S_0$. In \eqref{reverse} decrease $B$ to $B_0$. Henceforth write $T_x$ for $\ind_E T_x$, $B$ for its mean and $l$ for its mean trace.

\section{Replacing a dependent input}
The next argument recovers the entropy cost that would be lost by bounding each row separately. Write $\mu=\bigotimes_i\nu_i$ for the centred reference. Throughout this section $L$ is fixed and $n$ tends to infinity. For $m$ with $\sum_i m_i^4\le Ln$ put
\[
 r_m(z)=\prod_i\frac{\exp(sm_i z_i)}{\E_{\nu_i}\exp(sm_i X_i)},\qquad
 v(m)=s^2\sum_i\sigma_{\nu_i}^2m_i^2 .
\]

\begin{lemma}\label{pinning}
Let $Q$ be a law on $E$, and let the input $x$ carry a density matrix $\rho_x$ on $\mathbb C^d$. Assume $\log d=o(n)$. There is a finite randomized record $J$ of the input with $I(X;J)=o(n)$, for which, writing $m_J=\E_Q[X\mid J]$,
\[
 Z(z)=\E_Q[(k_X(z)-r_{m_J}(z))\rho_X],
 \qquad
 \int\Tr Z(z)^2\dd\mu(z)=o(1)\|\E_Q\rho_X\|_{\op}.
\]
The expectation includes the randomness of the record. Also $\bfun(r_m)=B(v(m))+o(1)$ uniformly on the indicated ball.
\end{lemma}
\begin{proof}
The inner products of two rows at $x,y\in E$ are
\begin{equation}\label{overlap}
          \langle k_x,k_y\rangle
           =\exp\left(s^2\sum_i\sigma_{\nu_i}^2 x_i y_i\right)+o(1),
\end{equation}
also when either or both rows are replaced by $r_x,r_y$ or by
$p_x(z)=\prod_i(1+sx_i z_i)$. Indeed $\max_i |sx_i|=O(n^{-1/4})$. In the one-site expansions \eqref{expansion}, or the ordinary exponential tilt expansions, the linear terms have bounded sum of squared norms and the remainders have sum of squared norms $O(s^4 n)=o(1)$. All deviations are centred, so Cauchy--Schwarz controls the summed errors in the inner products. The largest individual deviation norm tends to zero. This justifies multiplication. The same estimates and the triangular array central limit theorem applied to the log tilts give the law of $R_v$ whenever $v(m)\to v$, with uniformly bounded second moments of the likelihoods. This proves the last assertion.

We may therefore use $p_X,p_{m_J}$ in the first assertion. Indeed if $\bar\rho=\E_Q\rho_X$ then
\begin{equation}\label{rhoerr}
 \int\Tr(\E_Q g_{X,J}(z)\rho_X)^2\dd\mu(z)
 \le \|\bar\rho\|_{\op}\E_Q\|g_{X,J}\|_2^2 ,
\end{equation}
by applying Cauchy--Schwarz to the factorization through $\rho_X^{1/2}$, or by expanding the square and using $\Tr\rho_x\rho_y\ge0$. The row replacements have uniformly vanishing $L^2$ error by \eqref{overlap}.

Round each $X_i$ toward zero on a mesh of width $1/K$ after clipping to $[-K,K]$. Denote the letters by $U_i$, in an alphabet of size $A$. The mean squared rounding error per coordinate is at most $2(1+L)/K^2$, also for the conditional means by Jensen. Thus in both polynomials one may use the rounded values and their conditional means with error tending uniformly to zero as $K\to\infty$, by \eqref{overlap} and \eqref{rhoerr}. Further, we may keep only the terms of degree at most $k$. Orthogonality bounds the squared tail of either polynomial by $\sum_{j>k} C_{L,b,T}^j/j!$, since $s^2\sum \sigma_{\nu_i}^2 x_i^2$ is bounded.

It remains to produce one record for all monomials of these bounded degrees. The random conditioning argument follows the entropy chain rule used for self-decoupling by Brand\~ao and Harrow \cite[Lemmas 19--21]{bh}. Here the conditioning is classical, and we keep a quantum register $D$ in state $\rho_X$. Choose indices independently and uniformly with replacement. Record the indices and letters for the first $t$ draws, with $t$ uniform from $0$ to $h-1$ independently, and include $t$ in $J$. Then $I(X;J)\le h\log A$. Compare, for the next $j$ random indices, the conditional joint state of their letters and $D$ with the product of its individual marginals given $J$ and the indices. Its mean relative entropy is at most
\begin{equation}\label{info}
           \frac{j(j-1)\log A}{2h}+\frac{j\log d}{h}.
\end{equation}
Indeed let $a_t$ be the average conditional Shannon entropy of the next letter after $t$ draws, including the new index among the conditioning variables. The classical contribution is the average of $j a_t-\sum_{i=0}^{j-1}a_{t+i}$, giving the first term by cancellation. The remaining contribution is the mutual information between the $j$ letters and $D$ given the record and indices. It is the difference of the average von Neumann entropies of $D$ after $t$ and $t+j$ draws. These entropies lie in $[0,\log d]$, which gives the second term. This proof uses only the entropy formula for a direct sum of states. Take $h=\lceil\sqrt{n(1+\log d)}\rceil$, so both terms vanish for fixed $K,k$ and $h\log A=o(n)$.

For a set $S$ of $j$ distinct indices write
\[
 C_S=\E_Q\left[\rho_X\left(\prod_{i\in S}U_i-
                         \prod_{i\in S}\E_Q[U_i\mid J]\right)\right].
\]
By the trace norm Pinsker inequality and \eqref{info}, the average of $\|C_S\|_1$ over these sets is $o(1)$, since the product is bounded by $K^j$ and distinct draws have probability tending to one. For the trace norm inequality one may measure the positive part of the difference and apply scalar Pinsker. Moreover $\|C_S\|_{\op}\le 2K^j\|\bar\rho\|_{\op}$. Hence orthogonality gives
\[
   \sum_{j=1}^k s^{2j}\sum_{|S|=j}\left(\prod_{i\in S}\sigma_{\nu_i}^2\right)
                  \Tr C_S^2=o(1)\|\bar\rho\|_{\op},
\]
because $ns^2$ stays bounded. Let $K,k$ increase sufficiently slowly by diagonal choice. The estimates are uniform under a common bound $\log d\le o(n)$. This proves the lemma.
\end{proof}

\subsection{The entropy charged to a displacement}
Work in one block of $M$ of size $d$, largest eigenvalue $a_0$, and write $l_0=\Tr B$ in that block. In this paragraph $M,B,T,F'$ denote their restrictions. If $l_0<a_0/n$, replacing the mixture by $M$ costs squared metric error at most $C_L R l_0^2/a_0\le C_L R l_0/n$ by the row bound. Omit these blocks, also dropping their reverse charge. On any other block put $b_x=\Tr T_x$ and $dQ=b_x\dd\mu/l_0$. Testing the high projection in $D(F'\Vert M)$ gives
\begin{equation}\label{qcost}
 l_0D(Q\Vert\mu)\le \E D(F'\Vert M)+l_0(1+\log(nd)).
\end{equation}
Indeed on $E$ the measured reference mass is at most $\Tr M\le d a_0$ and the measured input mass is $b_x$. The unmeasured divergence is nonnegative.

Apply Lemma~\ref{pinning} with $\rho_x=T_x/b_x$ on positive mass. Replace $\int k_xT_x\dd\mu(x)$ by
\[
                l_0\sum_j \PP_Q(J=j)r_{m_j}\E_Q[\rho_X\mid J=j].
\]
The total matrix mass is still $B$, so the reverse charge is unchanged. Since $M\succeq a_0 I/R$ and $\|\bar\rho\|_{\op}=\|B\|_{\op}/l_0\le a_0/l_0$, the squared metric cost is at most
$(R/a_0)l_0^2 o(1)\|\bar\rho\|_{\op}=o(l_0)$ for fixed cutoffs. Sum over blocks and use the continuity estimate. Both output increments have squared metric norm $O_{L,R}(l_0)$ in expectation by \eqref{rhoerr} and the row bounds.

Finally, by entropy disintegration,
\begin{equation}\label{chargecost}
 l_0\sum_j\PP_Q(J=j)\sum_i I_{\nu_i}(m_{j,i})
       \le \E D(F'\Vert M)+o(n)l_0 .
\end{equation}
Indeed the conditional relative entropy against $\mu$ dominates the sum by testing linear functions. Its average is $D(Q\Vert\mu)+I_Q(X;J)$. Use \eqref{qcost} and $\log d\le\log d_n=o(n)$. The error is uniform in the blocks and no lower bound on $l_0$ independent of $a_0$ was used.

\section{Optimization and sharpness}
\begin{proof}[Proof of Theorem~\ref{quart}]\prf{quart}
First allow all log-concave changes in the family on the right of \eqref{formula}. For the upper bound apply Lemma~\ref{mix} to the regularized mixtures just obtained, block by block. By Lemma~\ref{pinning} and continuity of $B$ on compact intervals, the contribution per unit mass is at most
\[
 B\left(\frac{T}{n}\sum_i\sigma_{\nu_i}^2m_{z,i}^2\right)_++o(1)
       \le \frac{C_T(\mathcal P)}n\sum_i I_{\nu_i}(m_{z,i})+o(1).
\]
Use \eqref{chargecost} and sum. Since $l=O(S_0)$ and $H(F')\le H(F)$, this gives the upper bound after the arbitrary errors decrease. No gain is needed from tests with negative numerator.

For a given prior choose the linear tilt of $\pi_b$ with the same mean before centring. Such a field is unique since the mean increases strictly from $-\infty$ to $+\infty$. The ratio to this tilt is log-concave. The density difference is nonnegative on an interval and nonpositive outside. The two matching moments imply two outer signs unless the laws coincide. Subtract the chord of any convex function between the crossings to get convex domination by the tilt. This increases variance and the centred moment generating function, thereby decreasing $I$. Thus we may use just linear fields in \eqref{joint}.

For the lower bound take a finite list in \eqref{formula} of linear fields. Use numbers of coordinates with fractions converging to its weights. Take as alternative the product of exponential tilts of the centred coordinates to the prescribed means $m_i$, writing $g$ for its density. Then $H(g)=\sum I_{\nu_i}(m_i)$. Its output $Ag$ is $o(1)$ from $r_m$ in $L^2$. To see this, average \eqref{expansion} in each coordinate under the corresponding fixed tilt. The omitted $|sx|>1$ contributes less than every power of $s$ by \eqref{one} and the quartic tails. The resulting deviations have the same linear terms as the factors of $r_m$, with squared remainders summing to $o(1)$. Multiply inner products as in \eqref{overlap}. Thus $H(1-w+wAg)$ converges to the corresponding lognormal mixture entropy. With $q=1-w+wAg$ take $f=(1-w)q+wg$. The entropy is at most $wH(g)+O(1)$ and
\[
 N(f)\ge\log(1-w)+H(q)-o(1)
\]
by $\|Aq-1\|_2=o(1)$ and bounded $\|\log q\|_2$. These tests have finite costs by the moment bounds and $f\ge(1-w)^2$. Taking positive numerators and optimizing proves the lower bound in all the stated cases.

For the optimization, \eqref{fourth} gives $\sigma_\nu^2\le C$ and $I_\nu(m)\ge c m^4-C$ uniformly, by entropy duality. Also $I_\nu(m)\ge c m^2$ by the uniform subgaussian bound. Thus for the mean abscissa $u=\sum\alpha_j\sigma_{\nu_j}^2m_j^2$ the denominator is at least $\max(c'u,c'u^2-C')$. The numerator is zero through $Tu=v_*$ and at most $Tu/2$. Large fixed translations give positivity. In fact a single term suffices. For a Bernoulli variable $U$ of parameter $w$ independent of $G$, entropy disintegration gives
\[
 H(1-w+wR_v)=wv/2-I(U;\sqrt v U+G).
\]
The information is concave in $v$ by Guo, Shamai and Verd\'u \cite[Corollary 1]{gsv}. Thus $B$ is convex as a supremum of convex functions. Apply Jensen to $B_+$ and bound the resulting ratio by the largest individual one. A zero-cost component contributes zero to both sums. In a maximizing sequence $u$ stays in a compact subinterval of $(v_*/T,\infty)$ and the costs are bounded. Hence $m$ stays bounded. At escaping fields the centred variance tends to zero by the conditional two-copy computation in \eqref{fourth}, since $|U|\to\infty$ in probability for the midpoint there and $e^{-U^2 v^2}$ forces the conditional second moment to zero. This excludes escape. Continuity at finite fields and displacements follows by strict increase of the mean in the tilt parameter. This proves attainment.

It remains to compare the two maxima. Put $K(h)=\log\E_{\pi_b}e^{hX}$. For $u>0$ one has $K'(u)<uK''(0)$. Indeed the even Stein kernel
\[
 \tau(x)=e^{V(x)}\int_x^\infty y e^{-V(y)}\dd y,\qquad
                  V(x)=x^4/12-bx^2/2
\]
strictly decreases for $x>0$. The identity $\tau'=V'\tau-x$ proves it for $V'\le0$. Otherwise $V'(y)/y>V'(x)/x$ for $y>x$ gives $\tau(x)<x/V'(x)$. Integration by parts gives $K'(u)/u=\E_{\mu_u}\tau$, strictly less than $\E_{\pi_b}\tau=K''(0)$ by the increasing weight $\cosh(u|X|)$.

In a maximizing list for the bare law choose a component with $m>0$, reflecting its sign if necessary. For the cost of this component write $\xi>0$ for the optimizing parameter at zero field. Its field derivative at fixed centred displacement is
\[
 \left.\partial_h I_{\mu_h}(m)\right|_{h=0}
            =-K'(\xi)+\xi K''(0)>0 .
\]
The abscissa $\sigma_{\mu_h}^2m^2$ has derivative zero by symmetry. One can keep it fixed by changing $m$ with derivative zero. A small negative field therefore strictly decreases the denominator at fixed numerator. This proves the strict inequality.
\end{proof}

\section{The optimizing fields at both ends of the window}
Put $V=K''(0)$, $\kappa=-K^{(4)}(0)$ and
\[
  A=\min_{0<w<1}\frac{H_{\rm bin}(w)-\log(1-w)}w,\qquad
  D=\max_{v>v_*}\frac{12V^2 B(v)}{v^2}.
\]
Here $H_{\rm bin}(w)=-w\log w-(1-w)\log(1-w)$. Denote the two limits in Theorem~\ref{quart} by $C_T$ and $C_T^0$, respectively. In this section $h,m$ are any maximizing field and displacement, reflected together so that $m>0$, and $v=T K''(h)m^2$.

\begin{theorem}\label{ends}
One has $\kappa>0$ and $h<0$. As $T\downarrow0$,
\[
         C_T\sim C_T^0\sim D T^2,\qquad
         hm\longrightarrow-2 V^2/\kappa .
\]
Every limit of $v$ maximizes the expression for $D$, and $v$ stays in a compact subinterval of $(v_*,\infty)$. As $T\to\infty$, put $L=\kappa/(18 V^4)$ and $L_0=\kappa/(12 V^4)$. Then
\begin{align*}
 C_T &= TV^2\big(1-2\sqrt{2AL/T}+o(T^{-1/2})\big),\\
 C_T^0 &= TV^2\big(1-2\sqrt{2AL_0/T}+o(T^{-1/2})\big),\\
 h/m&\longrightarrow-1/(6V),\qquad v/\sqrt T\longrightarrow\sqrt{2A/L}.
\end{align*}
\end{theorem}
These limits concern the profile obtained after taking the number of coordinates to infinity. The fixed-dimensional low-precision limit in \cite{sharp} has a different optimization.

\begin{proof}\prf{ends}
For two independent draws under the bare law use $U=(X+X')/2$, $W=(X-X')/2$. Under a field $h$ the variance is twice the mean of $W^2$ with density tilted by $e^{2hU}$. The conditional expectation of $W^2$ strictly decreases with $|U|$ by the factor $e^{-U^2 W^2}$ in the conditional law. Thus $K''$ is even and strictly decreasing on the positive axis, by ordering the weights $\cosh(2hU)$. Its second derivative at zero is $8\Cov(U^2,W^2)<0$. At positive $\xi$ the centred log moment generating function is $\int_0^\xi(\xi-t)K''(h+t)\dd t$. Reflection of any positive $h$ increases it strictly. The cost at positive displacement therefore decreases strictly, and $h=0$ is excluded by the preceding derivative argument.

At fixed $v>v_*$ the displacement at field $h$ is $m=\sqrt{v/(TK''(h))}$. To analyze small $T$ put $m_0=\sqrt{v/(TV)}$. Uniformly for $h$ in compact sets, with $y=m+K'(h)\to+\infty$,
\[
          I_{\mu_h}(m)=y^4/12-by^2/2-hy+K(h)+O(1+\log y).
\]
Indeed for $P(x)=x^4/12-bx^2/2$ take the tangent field $P'(y)$. The integral of the exponential of minus the tangent remainder is comparable to $1/y$, by integrating over $|x-y|\le1/y$ and using
$P(y+t)-P(y)-tP'(y)=t^2(y^2/2+yt/3+t^2/12-b/2)\ge c y^2t^2$
for large $y$. Conversely every tangent test in the Legendre supremum has integral at least $c/y$ after factoring out its value at $y$, by choosing the favourable half of that same interval. This proves the estimate for the conjugate and hence the formula.

At field zero a fixed $v>v_*$ gives a positive multiple of $T^2$. The uniform bound $I\ge c m^4-C$ therefore confines $v$ to a compact subinterval of $(v_*,\infty)$ and bounds the field since $B(v)\le v/2$ and $K''(h)\to0$ at infinity. The expansion shows that the leading term is maximized at $h=0$, so every maximizing field tends to zero and the two leading constants follow. At the same $v$,
\[
 \frac{12 I_{\mu_h}(m)}{m_0^4}
 =1+\frac{\kappa}{V}h^2+\frac{4Vh}{m_0}
       -\frac{6b}{m_0^2}+o(h^2+m_0^{-2}).
\]
Comparing with zero first bounds $hm_0$. Completing the square and comparing with the minimizing choice gives the stated limit since $m/m_0\to1$.

For large $v$ we have $B(v)=v/2-A+o(1)$. Indeed in the binary Gaussian identity used above the mutual information increases to the binary entropy by vanishing classification error. Minimizers of $(I+\lvert\log(1-w)\rvert)/w$ stay away from one. They also stay away from zero, since at each fixed variance $v_0$ the limit there is $1+v_0/2$, and $v_0$ can be arbitrarily large. Convergence on the remaining compact interval is uniform by monotonicity and continuity.

Now $I_{\mu_h}(m)\ge m^2/(2V)$ by the variance bound, strictly for $m>0$. Taking $h=0$ and $m=T^{-1/4}$ gives $C_T^0/(TV^2)\to1$. Thus optimal choices satisfy $h\to0$, $m\to0$, $v\to\infty$, using the strict variance maximum, the fourth-power bound and the strict loss in $B$ at bounded $v$. Taylor inversion at zero gives
\[
 \frac{2V^2 I_{\mu_h}(m)}{K''(h)m^2}
 =1+\frac{\kappa}{V}\left(h+\frac m{6V}\right)^2
        +\frac{\kappa m^2}{18V^3}+o(h^2+m^2).
\]
Indeed the first three cost terms with $V_h=K''(h)$ are
$m^2/(2V_h)-K'''(h)m^3/(6V_h^3)
 +(3K'''(h)^2-V_hK^{(4)}(h))m^4/(24V_h^5)$.
The relative loss is therefore the displayed quadratic plus $2A/v$ to first order. The trial just used bounds $h^2+m^2+1/v$ by $O(T^{-1/2})$. Hence $v/\sqrt T$ is bounded above and away from zero. Minimizing $2A/v+Lv/T$ and making the square vanish proves both limits by uniqueness of the scaled minimum. With $h=0$ the square changes $L$ to $L_0$.
\end{proof}

\begin{question}
Does \eqref{joint} hold for the supremum over all finite matrix sizes, without a growth restriction?
\end{question}
The positive part of \eqref{beta} already controls arbitrary matrices in the threshold problem. The magnitude in \eqref{formula} also charges the entropy of a conditional displacement. For an exponentially large register the second term of \eqref{info} may persist throughout every record of sublinear length.

\end{document}